\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Forcing lines in generalized Connect Four are fixed-parameter tractable in width and in depth},pdfauthor={Yan Ru Pei},pdfkeywords={computational complexity, Connect Four, gravity games, forcing lines, immediate threats, fixed-parameter tractability, interval graphs, Helly property, NP}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}

\newcommand{\poly}{\mathrm{poly}}
\newcommand{\Prob}[1]{\textnormal{\textsc{#1}}}
\newcommand{\FL}{\mathrm{FL}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\Ptime}{\mathsf{P}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}

\newcommand{\flagbelow}{\textsf{below}}
\newcommand{\flagin}{\textsf{in}}
\newcommand{\flagabove}{\textsf{above}}
\newcommand{\none}{\textsf{none}}

\title{Forcing lines in generalized Connect Four are fixed-parameter tractable in width and in depth}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{December 3, 2026. DOI: \href{https://doi.org/10.5281/zenodo.24815367}{10.5281/zenodo.24815367}} %

\begin{document}
\maketitle

\begin{abstract}
Generalized Connect Four, played with gravity on a $w\times h$ board from a given position, is in $\PSPACE$, and no hardness result is known. We study forcing lines: sequences in which every move of the first player X leaves exactly one immediate threat, so that the reply of the second player O is forced, until X wins. We first prove that when O holds a standing column, a column whose two cells above its top would each complete a line of O while every non-vertical line through the lower of them already holds an O, X wins if and only if X has a forcing line. On such positions the game is therefore in $\NP$, and forcing lines are what a reduction built from one-tempo standing wins and immediate threats has to make hard. Our main theorem decides whether X has a forcing line inside a set $C$ of $k$ columns that no unblocked line joins to the other playable columns in time $2^{O(k\log k)}\cdot h\cdot\poly(w)$, and in time $2^{O(d\log d)}\cdot w\cdot\poly(h)$ when every column of $C$ has at most $d$ empty cells. The proof is a row sweep whose local time orders are glued by an extension lemma for interval families, which rests on the chordality of interval graphs and the Helly property of intervals. Assuming $\Ptime\neq\NP$, no family of positions whose interacting column groups are bounded in width or in depth makes forcing lines, or Connect Four with a standing column, $\NP$-hard.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

Connect Four is played on a vertical board of $w$ columns and $h$ rows. The two players drop pieces in turn into columns, each piece falls to the lowest empty cell of its column, and the first player to complete four of his pieces in a row, column or diagonal wins \cite[\S1.1]{allis88}. The standard $7\times 6$ game is a first-player win \cite{allis88}. In the generalized game the board and a position on it are the input, and the question is whether the player to move can force a win. This problem is in $\PSPACE$, since every play ends within $wh$ moves \cite[p.~1]{cw24}, and its complexity is open: Demaine and Hearn list Connect Four among the games ``whose complexities remain unstudied, to our knowledge'' \cite[\S7, p.~32]{dh09}, and Cutsinger and Wylie write that ``the complexity of the generalized game is still open'' \cite[abstract, p.~1]{cw24}. Without gravity the picture is different: Reisch proved Gobang (five in a row) $\PSPACE$-complete \cite{reisch80}, as reported in \cite[\S4.6, p.~12]{dh09}, Hsieh and Tsai record $\PSPACE$-hardness of $k$-in-a-row with one stone per move for $k\ge5$, citing Reisch \cite[Lemma~5, p.~92]{ht07}, and prove $\PSPACE$-completeness when each player places $p\ge2$ stones per move and $k-p\ge\max\{3,p\}$ \cite[Thm.~4, p.~99]{ht07}. Bonnet, Gaspers, Lambilliotte, R\"ummele and Saffidine show that Short $k$-Connect, a $k$-in-a-row game without gravity asked with a bound on the number of moves, is fixed-parameter tractable in that number \cite{bglrs17}. Gravity changes the threat structure: only the lowest empty cell of each column can be played, so an immediate threat has exactly one parrying cell, and threats interact through the parity of rows \cite[\S3]{allis88}.

\paragraph{Forcing lines and the standing column.} A \emph{forcing line} (Definition~\ref{def:forcing}) is a sequence of moves in which every move of X except the last leaves X with exactly one immediate threat and O with none, so that O's reply is forced, and which ends with a win of X. Write $\FL(\pi)$ for the property that X has a forcing line from $\pi$. A natural way to keep the attacker of a threat-based reduction from making quiet moves is to give the defender a win that needs a single free tempo, while the attacker proceeds by immediate threats. Under gravity the corresponding object is a \emph{standing column} (Definition~\ref{def:standing}): a column whose two cells above its top would each complete a line of O, while every non-vertical line through the lower of them already holds an O. Both conditions are needed: with the first alone, X can win by zugzwang without a forcing line. Our first result shows that such a column turns the game into the forcing-line problem.

\medskip\noindent\textbf{Proposition~\ref{prop:standing}.} \emph{If O holds a standing column, then X, to move, wins if and only if $\FL(\pi)$ holds. Hence Connect Four restricted to positions with a standing column is in $\NP$.}

\medskip
Under gravity the defender never has a choice against an immediate threat, so a reduction of this kind can show at most $\NP$-hardness, and the problem it has to make hard is $\FL$. This reading of reductions is informal; the proposition is the precise statement.

\paragraph{The main theorem.} Call a column \emph{active} if it has an empty cell. Two active columns interact when some line holds empty cells of both and is not already blocked for both players, that is, does not hold both an X and an O. For a set $C$ of active columns, $\FL_C(\pi)$ is the property that X has a forcing line all of whose moves lie in columns of $C$ (Definition~\ref{def:FLC}).

\begin{theorem}\label{thm:main}
Let $\pi$ be a well-formed position with X to move, and let $C$ be a set of $k$ active columns such that every line containing an empty cell of a column of $C$ and an empty cell of an active column outside $C$ holds both an X and an O (for example a component, Definition~\ref{def:component}). Then $\FL$ restricted to moves in $C$ is decidable in time $2^{O(k\log k)}\cdot h\cdot\poly(w)$. Symmetrically, if every column of $C$ has at most $d$ empty cells, it is decidable in time $2^{O(d\log d)}\cdot w\cdot\poly(h)$.
\end{theorem}

The proof (Section~\ref{sec:sweep}) is a sweep over windows of nine consecutive rows. A forcing line is guessed through local certificates: the cells it fills, their colours, the forced \emph{rounds} into which it splits, pointers from each move to the next move of its round, and the order of the rounds and moves restricted to the window. Whether a move is legal and which threats it makes depend only on cells within three columns and four rows, so every condition of a forcing line is a local check. The difficulty is global: the local orders must come from a single order of the whole line. Lemma~\ref{lem:interval} settles this, because each round occupies an interval of windows: total orders on interval families that agree on consecutive windows extend to one total order. The proof of that lemma uses that interval graphs are chordal \cite[\S1, p.~46]{lb62} and the Helly property of intervals \cite{helly23}. The sweep never uses any particular layout of the board, so Theorem~\ref{thm:main} holds on every well-formed board.

\paragraph{What it rules out.} The active columns fall into \emph{components}, the classes of the transitive closure of interaction. A position with no immediate threat of X decomposes over its components, after at most one forced opening round (Lemma~\ref{lem:decomp}), and Theorem~\ref{thm:main} applies to each component with whichever parameter is smaller. For fixed $k_0,d_0$ let $\mathcal W(k_0,d_0)$ be the class of well-formed positions, X to move, in which every component has at most $k_0$ columns or has at most $d_0$ empty cells in each of its columns.

\begin{corollary}\label{cor:nogadget}
\begin{itemize}
\item[(a)] For fixed $k_0,d_0$, $\FL$ is decidable in polynomial time on $\mathcal W(k_0,d_0)$, and so is Connect Four (\Prob{CF-Win}) on the positions of $\mathcal W(k_0,d_0)$ in which O holds a standing column.
\item[(b)] Assume $\Ptime\neq\NP$. Then no polynomial-time many-one reduction from an $\NP$-hard problem to $\FL$, or to \Prob{CF-Win} restricted to positions with a standing column of O (so that every output has one), has all its outputs in $\mathcal W(k_0,d_0)$ for fixed $k_0,d_0$: for all $k_0,d_0$, some output has a component with more than $k_0$ columns one of whose columns has more than $d_0$ empty cells.
\end{itemize}
\end{corollary}

So gadgets of bounded width, such as vertical wires, transducers or towers that live in a fixed group of mutually interacting columns, and gadgets of bounded depth, such as lanes on static ground, cannot give $\NP$-hardness on their own. A reduction must assemble one component that grows in width and in depth at the same time. Quantitatively, an instance is solved in polynomial time whenever every component $D$ has $k_D\log k_D=O(\log(wh))$ or $d_D\log d_D=O(\log(wh))$ (Corollary~\ref{cor:time}).

\paragraph{Scope.} We prove no hardness result for Connect Four. We do not know whether $\FL$ is decidable in polynomial time on all well-formed positions, where components may grow in width and depth together (Section~\ref{sec:open}). $\FL$ coincides with \Prob{CF-Win} only when O holds a standing column (Proposition~\ref{prop:standing}). Positions are well formed but need not be reachable from the empty board; reachability is not addressed.

\paragraph{Credits.} The rules are the commercial game's, with the draw rule and the nomenclature of Allis \cite{allis88}; the decision problem is fixed as in Section~\ref{sec:rules}. Sequences of threats that leave the defender a single reply are the idea behind threat-space search \cite{avh96}. The interval-graph facts used in Lemma~\ref{lem:interval} are Lekkerkerker and Boland's \cite[\S1, p.~46]{lb62} and Helly's \cite{helly23}. Proposition~\ref{prop:standing}, Lemma~\ref{lem:interval} as stated, Theorem~\ref{thm:main}, Lemma~\ref{lem:decomp} and the corollaries are new.

\paragraph{Organization.} Section~\ref{sec:rules} fixes the rules, defines forcing lines and proves Proposition~\ref{prop:standing}. Section~\ref{sec:interval} proves the extension lemma. Section~\ref{sec:sweep} proves Theorem~\ref{thm:main}, and Section~\ref{sec:consequences} the decomposition and the corollaries. Section~\ref{sec:open} lists open problems.

\section{Rules, forcing lines and the standing column}\label{sec:rules}

\paragraph{The game.} We use the game $\mathrm{CF}(w,h,4)$: a board of $w$ columns and $h$ rows, two players X (who moves first) and O, and positions that assign to each cell X, O or empty, with \emph{gravity}: a filled cell has only filled cells below it in its column. X is to move if the numbers of pieces are equal, and O is to move if X has one piece more. A move puts a piece of the player to move into the lowest empty cell of a column that is not full; there is no pass. A \emph{line} is a set of four consecutive cells in a row, a column or a diagonal of either direction. The game ends at the first move that completes a line of the mover, who wins; otherwise it ends in a draw when the board is full. These are the commercial rules, with the draw rule of Allis \cite[\S1.1]{allis88}. Pieces are never removed, so no position repeats and every play ends within $wh$ moves.

\paragraph{The decision problem.} A position is \emph{well formed} (WF) if it satisfies gravity, the number of X pieces minus the number of O pieces is $0$ or $1$, and no line is completed. \Prob{CF-Win} asks, for a WF position, whether the player to move has a winning strategy, that is, can force that one of his own moves completes a line; a draw counts as ``no''. The input size is $\Theta(wh)$. Throughout, $\pi$ is a WF position with equally many X and O pieces, so X is to move.

\paragraph{Conventions.} Cells are pairs (column, row), both counted from $0$, with row $0$ at the bottom. The \emph{top} of a column is its lowest empty cell, and a column is \emph{active} if it has one. A cell is \emph{static} if it is filled in $\pi$ and \emph{dynamic} if it is empty in $\pi$. A cell $q$ is a \emph{threat cell} of a player $P$ (a $P$-threat) if some line through $q$ has its other three cells occupied by $P$. A threat at $q$ is \emph{immediate} if $q$ is a top. A position is \emph{quiet} if neither player has an immediate threat. We use the following elementary facts. A move completes a line exactly when it is played at an immediate threat of the mover. Distinct tops lie in distinct columns, so one move occupies at most one of several immediate threats. A move at $c$ changes the set of tops only by removing $c$ and adding the cell above $c$ (if it exists). A threat cell of $P$ stays a threat cell of $P$ while it is empty, since pieces never move, and a piece of $P$ never creates a threat of the opponent.

\begin{definition}[forcing line]\label{def:forcing}
A \emph{forcing line} from $\pi$ is a sequence of cells $x_1,t_1,x_2,t_2,\dots,x_k$ ($k\ge1$) such that, when X plays $x_i$ and O plays $t_i$ in this order from $\pi$, every move is legal; after each $x_i$ with $i<k$, O has no immediate threat, and X has exactly one immediate threat, at $t_i$; after $x_k$, either X has completed a line, or O has no immediate threat and X has immediate threats at two distinct cells; and no $t_i$ completes a line of O. A \emph{prefix} is a sequence $x_1,t_1,\dots,x_i,t_i$ with $i\ge0$ of legal moves such that after each $x_j$ ($j\le i$) O has no immediate threat and X has exactly one, at $t_j$. We write $\FL(\pi)$ if there is a forcing line from $\pi$, or a prefix after which X has an immediate threat.
\end{definition}

For $i=0$ the prefix is empty, and the second alternative says that X has an immediate threat in $\pi$. The second alternative is redundant, since a prefix after which X has an immediate threat at $u$ extends by $u$ to a forcing line; we keep it because it is the form the sweep checks. In a forcing line no $x_i$ with $i<k$ completes a line, since the game would be over.

\begin{definition}[standing column]\label{def:standing}
A \emph{standing column} of $\pi$ is a column $S$ with top $s$ such that the cells $a$ directly above $s$ and $a'$ directly above $a$ exist and
\begin{itemize}
\item[(i)] each of $a$, $a'$ lies on a non-vertical line whose other three cells are occupied by O in $\pi$;
\item[(ii)] every non-vertical line through $a$ contains an O piece of $\pi$.
\end{itemize}
\end{definition}

By (i), O wins at once if X plays $s$ without completing a line; by (ii), once O occupies $s$, the cell $a$ is no threat cell of X while it is empty (Step~4 below).

\begin{proposition}\label{prop:standing}
Let $\pi$ be a WF position with X to move that has a standing column $S$. Then X has a winning strategy from $\pi$ if and only if $\FL(\pi)$ holds. In particular, \Prob{CF-Win} restricted to such positions is in $\NP$.
\end{proposition}

\begin{proof}
($\Leftarrow$) X plays $x_1,x_2,\dots$ as long as O answers $t_1,t_2,\dots$. After $x_i$ with $i<k$, O has no immediate threat, so O's reply completes no line. If O plays a cell $u\neq t_i$, then $u$ is a top of another column, so $t_i$ stays a top, and the line that makes $t_i$ a threat of X keeps its three X pieces; X completes it at $t_i$. After $x_k$ X has won, or O has no immediate threat and X has two at distinct cells; O's reply completes no line and occupies at most one of these cells, and the other stays a top with its line intact, so X completes a line next. In the prefix case X has an immediate threat after $t_i$ and completes a line at once. In every case the board is not full while X has an immediate threat, so the game does not end in a draw first.

($\Rightarrow$) Let $\sigma$ be a winning strategy of X from $\pi$. Let O play by the following policy $\tau$: ($\tau_1$) if O has an immediate threat, complete a line there; ($\tau_2$) otherwise, if X has exactly one immediate threat, occupy it; ($\tau_3$) otherwise, if X has no immediate threat and $s$ is empty, play $s$; ($\tau_4$) otherwise play any legal move. Since $s$ is the top of $S$ in $\pi$, $s$ is empty exactly when no piece has been put into $S$, and then $s$ is the top of $S$. Consider the play of $\sigma$ against $\tau$. Since $\sigma$ wins, the play ends with a move of X that completes a line, and O never completes a line.

\emph{Step 1.} After every X move that does not end the game, O has no immediate threat, since otherwise ($\tau_1$) completes a line.

\emph{Step 2.} If X plays $s$ without completing a line, then $a$ becomes the top of $S$, and $a$ is a threat cell of O by (i), since the three O pieces of its line are pieces of $\pi$. This contradicts Step~1. So X plays $s$ only with the move that ends the play.

\emph{Step 3.} Suppose that O plays $s$ at some turn and that X has no immediate threat right after this move. Then O wins, a contradiction. Indeed, $a$ is now the top of $S$ and an immediate threat of O by (i), and X cannot complete a line. If X does not play $a$, then $a$ stays the top of $S$ and its line of O stays intact, and ($\tau_1$) completes it. If X plays $a$, then $a'$ becomes the top of $S$, an immediate threat of O by (i), and ($\tau_1$) completes it.

\emph{Step 4.} After O occupies $s$, the cell $a$ is not a threat cell of X. Its non-vertical lines contain an O piece by (ii). Of its vertical lines, those that reach below $a$ contain $s$, which holds O, and the one that starts at $a$ consists of $a$ and three cells above it, which are empty.

\emph{Claim.} Every X move of the play completes a line or leaves X with an immediate threat. Suppose not, and let $m$ be the first X move that does neither. By Step~2, $m\neq s$. We show that $s$ is still empty before $m$. X has not played $s$ before $m$, by Step~2. Suppose that O played $s$ before $m$; consider which rule of $\tau$ chose it. Rule ($\tau_1$) does not apply, since O never completes a line. Under ($\tau_2$), X had exactly one immediate threat, at $s$. After O's move the other tops are still no threats of X, since O's piece creates none, and the new top $a$ is not one by Step~4; this contradicts Step~3. Under ($\tau_3$), X had no immediate threat after his preceding move, and that move did not end the game, so it is an X move before $m$ that neither completes a line nor leaves an immediate threat, contradicting the choice of $m$. Under ($\tau_4$), X's next move must complete a line: otherwise, by the argument of Step~3, O completes a line at $a$ or at $a'$. That move ends the play; but it is $m$ or comes before $m$, and $m$ completes no line, a contradiction. Hence $s$ is empty before $m$, and also after $m$. After $m$ the game goes on, because $m$ completes no line and the board is not full. O has no immediate threat by Step~1, and X has none by the choice of $m$, so O plays $s$ by ($\tau_3$). Right after this move X has no immediate threat: the tops other than $a$ were tops after $m$, O's piece creates no threat of X, and $a$ is not a threat cell of X by Step~4. This contradicts Step~3 and proves the claim.

\emph{The forcing line.} Let $x_1,x_2,\dots,x_n$ be the X moves of the play and $t_i$ O's reply to $x_i$. Let $k$ be the least index such that $x_k$ completes a line or leaves X with at least two immediate threats; it exists because $x_n$ completes a line. For $i<k$, $x_i$ completes no line, so by the claim X has an immediate threat after $x_i$, exactly one by the choice of $k$; O has none by Step~1, so ($\tau_2$) makes $t_i$ that threat. After $x_k$, X has completed a line, or X has two immediate threats, which lie at distinct cells, and O has none by Step~1. No $t_i$ completes a line of O. So $x_1,t_1,\dots,x_k$ is a forcing line from $\pi$, and $\FL(\pi)$ holds.

Membership in $\NP$: whether $\pi$ has a standing column is decided by inspecting each column and $O(1)$ lines per column. A forcing line or a prefix has at most $wh$ cells, and each condition of Definition~\ref{def:forcing} is checked in polynomial time.
\end{proof}

\section{Total orders on interval families}\label{sec:interval}

\begin{lemma}[band orders extend]\label{lem:interval}
Let $\mathcal R$ be a finite set of objects. Each $R\in\mathcal R$ comes with a nonempty interval $I(R)$ of integers, its \emph{bands}. For every integer $r$ let $<_r$ be a total order on $P_r=\{R: r\in I(R)\}$, such that $<_r$ and $<_{r+1}$ agree on $P_r\cap P_{r+1}$. Then some total order on $\mathcal R$ agrees with every $<_r$.
\end{lemma}

\begin{proof}
Two objects with overlapping intervals are ordered the same way by every $<_r$ with $r$ in the intersection, since the intersection is an interval and consecutive orders agree. This orients every edge of the interval graph $G$ on $\mathcal R$, in which two objects are adjacent when their intervals meet. Suppose the orientation has a directed cycle, and take a shortest one. It has length at least $3$, since every edge has one orientation. If its length is at least $4$, then, since interval graphs are chordal (\cite[\S1, p.~46]{lb62}, condition~($\alpha$): an interval graph contains no ``irreducible cycle with more than three points''), the cycle has a chord, and either orientation of the chord closes a shorter directed cycle. If its length is $3$, its three intervals pairwise intersect, so by Helly's theorem in dimension one \cite{helly23} some band $r$ lies in all three; then $<_r$ orders them transitively, a contradiction. So the orientation is acyclic, and any linear extension of it agrees with every $<_r$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}: a row sweep}\label{sec:sweep}

\subsection{Restricted forcing lines and the pre-checks}

\begin{definition}[components]\label{def:component}
On a WF board, two active columns are \emph{linked} when some line holds empty cells of both and does not hold both an X and an O. The \emph{components} are the classes of the transitive closure of this relation.
\end{definition}

If a line holds an empty cell of a component $D$ and an empty cell of an active column outside $D$, then it holds both an X and an O, since otherwise the two columns would be linked. So components satisfy the hypothesis of Theorem~\ref{thm:main}.

\begin{definition}[forcing lines in $C$]\label{def:FLC}
For a set $C$ of active columns, a forcing line or a prefix is \emph{in $C$} if all its cells lie in columns of $C$. $\FL_C(\pi)$ holds, and we say that $\FL$ restricted to moves in $C$ holds, if there is a forcing line in $C$ from $\pi$, or a prefix in $C$ after which X has an immediate threat. A \emph{winning line in $C$} is a forcing line in $C$ or such a prefix. When $C$ is the set of all active columns we call it a \emph{winning line from $\pi$}.
\end{definition}

Fix $\pi$ and $C$ as in Theorem~\ref{thm:main}. The immediate threats of $\pi$ are found in time $h\cdot\poly(w)$.

\paragraph{Pre-checks.} If $\pi$ has an immediate threat of X, $\FL$ holds, and so does $\FL_C$ (the empty prefix). If $\pi$ has no immediate threat of X and at least two of O, $\FL$ fails, and so does $\FL_C$: X cannot complete a line at once, and his first move leaves one of them in place. If $\pi$ has an immediate threat of O outside $C$, $\FL$ restricted to $C$ fails, for the same reason. In these cases the sweep is not run. If $\pi$ has exactly one immediate threat of O, at a cell $q$ of $C$, the first move of the opening round (below) must be $q$.

\subsection{Rounds, certificates and local correctness}

Let $\lambda$ be a winning line in $C$. We \emph{cut it at its first win}: we stop it at the first move after which X has completed a line, or O has no immediate threat and X has at least two, or (after a move of O) X has an immediate threat. The result is again a winning line in $C$. A \emph{round} of $\lambda$ is a maximal block of consecutive moves that starts with a move of X at a quiet position and continues through forced steps, in which X occupies O's single immediate threat, up to the next quiet position, or up to the end of $\lambda$. The only exception is the first round when $\pi$ has an immediate threat of O: it starts at $\pi$, which is not quiet, and we call it the \emph{opening round}. The last round is the \emph{winning round}.

\paragraph{Certificates.} A winning line $\lambda$ in $C$ determines:
\begin{itemize}
\item the set $F$ of cells it fills (in every column a run of cells directly above the static part);
\item their colours;
\item the partition of $F$ into rounds;
\item the order of the moves inside each round, recorded as a \emph{pointer} from each move to its round's next move (a cell, or $\none$ for a round's last move);
\item the order of the rounds.
\end{itemize}
Conversely, these data determine a \emph{candidate}: play the rounds in the given order, each in its own order, with the opening round marked when $\pi$ has an immediate threat of O, and the last round marked as the winning round.

For a move $e$ at cell $c=(x,y)$ let $N(e)$ be the set of cells $(x',y')$ with $|x'-x|\le3$ and $|y'-y|\le4$, the cells within three columns and four rows of $c$. Let $T(e)$ be the set consisting of the cell above $c$ and of the tops, just after $e$, that lie on a line through $c$; these are the tops whose status $e$ can change. Every line through $c$ or through the cell above $c$ lies in $N(e)$, and so does every line through $c$ and a cell of $T(e)$. For every cell of $T(e)$ the cell below it lies in $N(e)$, so whether it is a top is read in $N(e)$. The statuses below are computed from the lines that lie inside $N(e)$, on the contents of $N(e)$ at $e$'s moment: a cell of $N(e)$ is filled before $e$ if it is static or its move precedes $e$, and after $e$ if, in addition, it is $c$. An X move $e$ \emph{wins} if it completes a line or leaves at least two X-threat tops in $T(e)$; an O move $e$ \emph{wins} for X if some top in $T(e)$ is an X-threat after $e$. Call the candidate \emph{locally correct} if every move $e$ satisfies:
\begin{itemize}
\item[(C1)] $e$ is legal (a top), X and O alternate within the round, and the round begins with X.
\item[(C2)] After an X move, no top in $T(e)$ is an O-threat. If the move does not win, it completes no line, and there is exactly one X-threat top in $T(e)$; it is the cell of the round's next move, which is an O move.
\item[(C3)] After an O move that does not win, no top in $T(e)$ is an X-threat. Either there is exactly one O-threat top in $T(e)$, and it is the cell of the round's next move (an X move), or there is none and $e$ ends its round.
\item[(C4)] Before the first move $e$ of a round, no top that lies on a line through $c$ is a threat of either player, read in $N(e)$ on the contents before $e$. (This is implied by (C3) at the preceding move and by the pre-checks; it is checked for convenience and is not used in Lemma~\ref{lem:local}(b).) This applies to every round except the opening round when $\pi$ has one immediate threat of O; the opening round starts at that cell (pre-checks).
\end{itemize}
Finally, the opening round, if there is one, comes first, the last round is the winning round, and a move wins exactly when it is the last move of the winning round.

\begin{lemma}[local correctness]\label{lem:local}
Suppose that $\pi$ passes the pre-checks. (a) The candidate given by a winning line in $C$, cut at its first win, with its rounds, is locally correct. (b) Every locally correct candidate is a winning line in $C$.
\end{lemma}

\begin{proof}
(a) Let $\lambda$ be a winning line in $C$ cut at its first win. Before each of its moves every top other than the expected cell defined in (b) is quiet: before the first move of a round the position is quiet, or it is $\pi$ with its single threat of O at the round's first move; before a forced move the only immediate threat is the one being occupied, since X has none after a move of O that is not the last (cut) and O has none after a move of X. So, by the argument of (b), the statuses read in $N(e)$ are the true ones. No X move of $\lambda$ completes a line: X would have had an immediate threat before it, which is excluded at $\pi$ by the pre-checks and after a move of O by the cut. Now (C1)--(C4) are conditions of Definition~\ref{def:forcing} and of the definition of rounds: after a move of X that is not the last, O has no immediate threat and X has exactly one, at the next move; after a move of O that is not the last, X has no immediate threat, and O has at most one, which X must occupy at once (X cannot complete a line, and any other move leaves it in place), or none, and then a new round starts. The last move wins by the cut, and no earlier move wins.

(b) By induction on the moves: before each move $e$, every top other than the \emph{expected cell}, the cell of the pending next move (that is, $e$'s own cell if $e$ is not a round's first move, and $q$ before the first move of the opening round), is quiet. This holds at the start by the pre-checks. A move $e$ at $c$ changes the status only of the tops in $T(e)$. For such a top $u$ other than the cell above $c$, the lines through $u$ that avoid $c$ are unchanged by $e$, and by the induction hypothesis they made $u$ no threat before $e$ (the expected cell before $e$ was $c$ itself, or there was none). The true status of $u$ after $e$ is therefore given by the lines through $u$ and $c$, which lie inside $N(e)$. For the cell above $c$, all its lines lie inside $N(e)$. So (C2) and (C3) check the true statuses of exactly the tops that change, and the induction step holds. Hence every condition of the forcing-line definition, which concerns the moved cell and the statuses of tops, holds: after a non-winning X move O has no immediate threat and X has exactly one, at the next move, which O plays and which completes no line of O, since it was no threat of O; after a non-winning O move X has no immediate threat, and O has one, which X occupies next, or none; and the candidate ends with a win of X.
\end{proof}

\subsection{The sweep}

Bands are windows of nine consecutive rows; band $r$ consists of rows $r,\dots,r+8$. Bands that reach below row $0$ or above row $h-1$ are padded with virtual empty rows that hold no cells. Static cells and columns outside $C$ are read directly from $\pi$. The state for band $r$ is the restriction of a certificate to rows $r,\dots,r+8$ of the columns of $C$:
\begin{itemize}
\item which cells are filled and their colours;
\item the rounds having a cell there, at most $9k$ of them, with a total order on them, and for each round two bits that mark it as the opening round and as the winning round;
\item for each such round, the order of its moves inside the band, and a first flag and a last flag, each with three values: the round's first (last) move lies $\flagbelow$, $\flagin$ or $\flagabove$ the band; the value $\flagin$ names the least (greatest) of the round's moves in the band order;
\item for each move $e$ in the band, its pointer: a cell of $N(e)$ or $\none$;
\item one bit recording whether the winning round has appeared in this band or an earlier one.
\end{itemize}
A transition from band $r$ to band $r+1$ forgets row $r$ and guesses row $r+9$: new cells, their rounds and pointers, and where new rounds and new moves are inserted into the orders. A round of band $r+1$ continues a round of band $r$ if it has a move in the eight common rows; otherwise it is new. Consecutive states must agree on the eight common rows, and the flags must follow the transition rule:
\begin{itemize}
\item $\flagbelow$ stays $\flagbelow$;
\item $\flagin$ stays $\flagin$, naming the same move, while the named move remains in view, and turns $\flagbelow$ when its row is forgotten;
\item $\flagabove$ turns $\flagin$ only when the new row holds the named move, and otherwise stays $\flagabove$.
\end{itemize}
A new round has neither flag $\flagbelow$. A round may leave the sweep only if both its flags would be $\flagbelow$ in the next band; its first or last move may lie in the row being forgotten. A new round may be marked winning only if no winning round has appeared before. The bit of band $r+1$ is the bit of band $r$, set to one if band $r+1$ holds the winning round; once set it stays set. The sweep starts and ends with the empty state, at bands that lie entirely below row $0$ and entirely above row $h-1$.

In $e$'s \emph{middle band} ($e$'s row is the band's middle row, so $N(e)$ lies inside the band) the sweep checks:
\begin{itemize}
\item (C1)--(C4), the rule that a move wins exactly when it is the last move of the winning round, and the rule that $e$ is the first move of the opening round exactly when $\pi$ has an immediate threat of O and $e$ is at its cell; here $e$ is its round's first (last) move when the first (last) flag is $\flagin$ and names $e$;
\item that $e$'s pointer is the in-band successor of $e$ in its round's order, or $\none$ exactly when $e$ is its round's last move, and that the pointer's target is the cell named in (C2) or (C3);
\item that exactly one move points to $e$, unless $e$ is its round's first move. Any move pointing to $e$ lies within three rows of $e$, hence in $e$'s middle band.
\end{itemize}
The contents of $N(e)$ at $e$'s moment come from the band orders, because any two cells of $N(e)$ lie in the band: rounds are played as blocks in the band's order of rounds, and the moves of one round in its band order. If $\pi$ has an immediate threat of O at $q$, the sweep also checks, in $q$'s middle band, that $q$ is filled. The sweep accepts if every band passes, the opening round is first in every band where it appears, the winning round is last in every band where it appears, and the winning round has appeared by the end. Rounds that no band places after the winning round, or before the opening round, can be ordered after the opening round and before the winning round in a linear extension, so this is enough (see Soundness).

\subsection{Soundness, completeness and the count}

\paragraph{Soundness.} Take an accepted sequence of band states and fix a round. It is present in a consecutive range of bands, from the band where it is new to the last band before it leaves, and it has a move in each of them. Each move's bands, those containing its row, form an interval, and the round's orders in consecutive bands agree on common moves, so Lemma~\ref{lem:interval} applied to the moves of the round gives a total order $\prec$ agreeing with every band. Every pointer goes to an in-band successor, hence points $\prec$-forward, and the pointer relation has no cycle. The $\prec$-least move has no move pointing to it, so by the predecessor check it is flagged as the round's first move; the $\prec$-greatest move has no in-band successor, so its pointer is $\none$ and it is flagged as the last move. So the round has a first and a last move, by the pointer checks; it has only one of each, because the flags are consistent along the bands where the round is present, read $\flagabove^*\,\flagin^+\,\flagbelow^*$ there, and name one move while it stays in view. So every move except the round's first has exactly one move pointing to it, every move except the last points to exactly one move, and the first move has none pointing to it. An acyclic relation with these degrees and a single first move is a single path from the first move to the last, and $\prec$, which extends it, is the path order. Consecutive moves on the path are at most three rows apart, since the check places a pointer's target in $T(e)$, so the bands in which the round has a move form an interval. Lemma~\ref{lem:interval} applied to the rounds gives a total order of the rounds agreeing with every band. In its orientation the opening round has no predecessor and the winning round no successor, since this is checked in every band where they appear, so a linear extension can put the opening round first and the winning round last. (If they are the same round, no other round shares a band with it, and we play it alone. Dropping the other rounds changes no check at its moves: each check at a move $e$ reads only $N(e)$, which lies in $e$'s middle band, where no other round has a move.) The winning round is unique, and so is the opening round, whose first move is at the cell of $\pi$'s threat of O. Play the rounds as blocks in that order, each along its path. In the resulting candidate the next move of every move is its pointer's target, which is the relation the checks used, and the restriction of the candidate's order to every band is that band's state, flags included. So every condition was checked on the candidate's true band contents. The candidate is locally correct, and by Lemma~\ref{lem:local}(b) it is a winning line in $C$.

\paragraph{Completeness.} Take a winning line in $C$, cut at its first win. The restrictions of its certificate to the bands, with its pointers, truthful flags and the marks of its opening and winning rounds, are accepted states, by Lemma~\ref{lem:local}(a).

\paragraph{Count.} A band holds at most $9k$ cells and at most $9k$ rounds. Two orders on them, a pointer per cell (at most $63$ targets) and $O(1)$ bits per round (flags and marks) give $2^{O(k\log k)}$ states per band. Each transition is checked in $\poly(w)$ time, over $h+O(1)$ bands, so the sweep, a reachability search over the layered graph of states, runs in time $2^{O(k\log k)}\cdot h\cdot\poly(w)$.

\paragraph{The column sweep.} For the second statement, sweep columns instead of rows, with windows of seven consecutive columns holding their at most $7d$ dynamic cells of columns of $C$, padded and started and ended as before; a move's middle window contains $N(e)$. The same pointer and flag rules apply. Consecutive moves of a round are at most three columns apart, so the column windows of a round again form an interval, and pointers and predecessors lie in a move's middle window. The count is $2^{O(d\log d)}$ states per window, over $w+O(1)$ windows, each transition checked in $\poly(h)$ time. This gives $2^{O(d\log d)}\cdot w\cdot\poly(h)$ and proves Theorem~\ref{thm:main}. \qed

\section{Consequences}\label{sec:consequences}

The decomposition below is how Theorem~\ref{thm:main}, a statement about one set $C$, decides $\FL$ on a whole board.

\begin{lemma}[decomposition]\label{lem:decomp}
Let $\pi$ be a WF position with X to move.
\begin{itemize}
\item[(a)] If X has an immediate threat, $\FL(\pi)$ holds. If X has none and O has at least two, $\FL(\pi)$ fails.
\item[(b)] If $\pi$ is quiet, $\FL(\pi)$ holds if and only if $\FL_D(\pi)$ holds for some component $D$.
\item[(c)] Suppose that X has no immediate threat and O has exactly one, at $q$. Every winning line from $\pi$ begins with the same forced play: X plays $q$; after an X move that does not win, O occupies X's single immediate threat; after an O move, X occupies O's single immediate threat. This play is computed in time $\poly(wh)$, and $\FL(\pi)$ holds if and only if it reaches a win of X, or reaches a quiet position $\pi_1$ with $\FL(\pi_1)$. The components of $\pi_1$ are contained in components of $\pi$, and no column has more empty cells in $\pi_1$ than in $\pi$.
\end{itemize}
\end{lemma}

\begin{proof}
We use the fact proved after Definition~\ref{def:component}: a line that contains dynamic cells of two different components holds both an X and an O in $\pi$, so it is never a threat line and is never completed. Hence the dynamic cells of a line that is a threat line at some moment, or is completed, all lie in one component.

(a) The first part is the empty prefix. In the second, X's first move completes no line and leaves one of O's threats in place.

(b) A forcing line in $D$ is a forcing line from $\pi$, so one direction is immediate. Conversely, a prefix after which X has an immediate threat at $u$ extends by $u$ to a forcing line, so let $\lambda=x_1,t_1,\dots,x_k$ be a forcing line from $\pi$ with $k$ least; if X has an immediate threat before $x_k$, replace $x_k$ by it. Then X has no immediate threat before any $x_i$ that does not complete a line: before $x_1$ because $\pi$ is quiet, and before $x_i$ with $1<i\le k$ by the choice of $\lambda$. So for $i<k$ the threat at $t_i$ is created by $x_i$: $t_i$ is the cell above $x_i$, or a line through $t_i$ and $x_i$ has its other cells occupied by X. Both cells are dynamic, so $t_i$ lies in the component of $x_i$. Let $D$ be the component of $x_k$. If $x_k$ leaves two immediate threats, both are created by $x_k$ and lie in $D$; if $x_k$ completes a line, the dynamic cells of that line lie in $D$. Let $\lambda_D$ be the subsequence of the moves of $\lambda$ in columns of $D$; it consists of whole steps $(x_i,t_i)$ and of $x_k$. Compare the position after a prefix of $\lambda_D$ with the position after the corresponding prefix of $\lambda$. They agree on the columns of $D$ and on all static cells. The status of a top in $D$ is the same in both, because a line through it that contains a dynamic cell outside $D$ is never a threat line. A top outside $D$ is, along $\lambda_D$, a top of $\pi$, and its lines either are lines of $\pi$ with unchanged contents or contain a dynamic cell of $D$ and are never threat lines; so it is quiet, as in $\pi$. Hence every condition of Definition~\ref{def:forcing} holds for $\lambda_D$, which is a forcing line in $D$.

(c) X cannot complete a line at once, so X's first move must be $q$, since otherwise O's threat at $q$ remains. After a move $x$ of X: if $x$ completes a line, or O has no immediate threat and X has two, X has won; if O has an immediate threat, or X has none, no winning line continues; otherwise O's reply is X's single immediate threat. After a move of O: if X has an immediate threat, X has won (prefix); if O has two or more and X none, X cannot cover both and no winning line continues; if O has one, X must occupy it; if O has none, the position $\pi_1$ is quiet and the rest of a winning line is a winning line from $\pi_1$, and conversely. Each step is computed in $\poly(wh)$ time and there are at most $wh$ steps. If two columns are linked in $\pi_1$, through a line that holds empty cells of both and not both colours, the same line links them in $\pi$, since the cells empty in $\pi_1$ are empty in $\pi$ and the pieces of $\pi$ are pieces of $\pi_1$. So the components of $\pi_1$ are contained in those of $\pi$. Empty cells only become filled.
\end{proof}

For a component $D$ write $k_D$ for its number of columns and $d_D$ for the largest number of empty cells in a column of $D$.

\begin{corollary}\label{cor:time}
There is a constant $c$ such that $\FL(\pi)$ is decidable in time
\[
(wh)^c\cdot\max_D\,\min\bigl\{2^{c\,k_D\log(k_D+1)},\,2^{c\,d_D\log(d_D+1)}\bigr\},
\]
the maximum taken over the components $D$ of $\pi$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:decomp}(a), then (c) if O has one immediate threat, and then (b) to the quiet position obtained, $\pi$ or $\pi_1$. Its components are found in $\poly(wh)$ time, and each is contained in a component $D$ of $\pi$, with at most $k_D$ columns and at most $d_D$ empty cells per column. By Definition~\ref{def:component} each satisfies the hypothesis of Theorem~\ref{thm:main}. For each, run the two algorithms of Theorem~\ref{thm:main} in alternation and stop when one finishes. There are at most $w$ components.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:nogadget}]
(a) On $\mathcal W(k_0,d_0)$ the bound of Corollary~\ref{cor:time} is $(wh)^c\cdot 2^{O(k_0\log k_0+d_0\log d_0)}$, a polynomial for fixed $k_0,d_0$. On positions with a standing column, \Prob{CF-Win} equals $\FL$ by Proposition~\ref{prop:standing}. (b) If such a reduction had all its outputs in $\mathcal W(k_0,d_0)$, then running it and deciding its output by (a) would put the $\NP$-hard problem in $\Ptime$. A position outside $\mathcal W(k_0,d_0)$ has a component with more than $k_0$ columns and with a column of more than $d_0$ empty cells.
\end{proof}

\section{Open problems}\label{sec:open}

\begin{enumerate}
\item Is $\FL$ decidable in polynomial time on all WF positions, or is it $\NP$-hard? By Corollary~\ref{cor:nogadget}, a hardness proof must build components that grow in width and in depth at once. If its positions have a standing column of O, then by Proposition~\ref{prop:standing} it also gives $\NP$-hardness of \Prob{CF-Win}.
\item Is \Prob{CF-Win} $\PSPACE$-hard? By Proposition~\ref{prop:standing}, a reduction whose positions all have a standing column of O cannot show $\PSPACE$-hardness unless $\NP=\PSPACE$. Such a reduction would have to give the defender choices, for example through standing wins slower than one tempo, or through zugzwang, where both players make only moves that leave the opponent no immediate threat.
\item Do these results transfer to positions reachable from the empty board? None of our statements uses reachability.
\end{enumerate}

\paragraph{Acknowledgment and AI assistance.}
Under the author's direction, AI assistants (Anthropic's Claude) developed the arguments, drafted this paper, and searched for precedents.

\end{document}